\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Diameters of Schrijver graphs},
  pdfauthor={Tejasvi Singh Tomar}
}

\newcommand{\SG}{\mathrm{SG}}
\newcommand{\KG}{\mathrm{KG}}
\DeclareMathOperator{\diam}{diam}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ta}{\mathsf{a}}
\newcommand{\tb}{\mathsf{b}}
\newcommand{\tn}{\mathsf{0}}
\newcommand{\tw}{\mathsf{2}}
\newcommand{\sd}{\mathbin{\triangle}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Diameters of Schrijver graphs]{Diameters of Schrijver graphs}
\author{Tejasvi Singh Tomar}
\date{December 2026}

\begin{document}

\begin{abstract}
The Schrijver graph $\SG(n,k)$ has as vertices the $k$-subsets of $\{1,\dots,n\}$ with no two cyclically consecutive elements, two of them adjacent when disjoint. We prove that the diameter of $\SG(n+1,k)$ is at most the diameter of $\SG(n,k)$ for all $n\ge2k+1$, which was conjectured by Ledezma, Pastine, Torres and Valencia-Pabon. We determine the diameter in two cases. It is $\lceil3k/4\rceil$ for $\SG(2k+2,k)$, which corrects the value stated in their paper when $k\equiv2\pmod4$ and $k\ge6$, and it is $3\lfloor k/5\rfloor+\min\{k\bmod5,3\}$ for $\SG(2k+3,k)$. For all $r\ge1$ we show that the diameter of $\SG(2k+r,k)$ is at least $2\lfloor(k-1)/(r+1)\rfloor+1$, and for $r\ge2$ that it is at most $\lceil k/\lfloor r/2\rfloor\rceil+1$. So it is $(2+o(1))k/r$ when $r$ and $k/r$ tend to infinity, asymptotically twice the diameter of the Kneser graph $\KG(2k+r,k)$. We also report exact diameters of $\SG(2k+r,k)$ for $3\le r\le 7$ and many $k$, computed by breadth-first search. Another conjecture of Ledezma et al., that the diameters for $r$ and $r+1$ differ by at most one if $2\le r\le k-2$, is false: for $r=2$ it fails for all $k\ge14$, and the smallest counterexample is $\diam(\SG(22,10))=8$, $\diam(\SG(23,10))=6$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For integers $n\ge 2k\ge2$, the Schrijver graph $\SG(n,k)$ is the subgraph of the Kneser graph $\KG(n,k)$ induced by the $k$-subsets of $[n]=\{1,\dots,n\}$ that contain no two cyclically consecutive elements; two vertices are adjacent when they are disjoint. Schrijver~\cite{Schrijver} showed that $\SG(n,k)$ is vertex-critical with chromatic number $n-2k+2$. We write $\diam(G)$ for the diameter of a graph $G$, and $n=2k+r$.

Ledezma, Pastine, Torres and Valencia-Pabon~\cite{LPTV} studied $\diam(\SG(2k+r,k))$. They showed that it equals $k$ for $r=1$ (then $\SG(2k+1,k)$ is the cycle $C_{2k+1}$), $2$ for $r\ge2k-2$ and $k\ge2$, $3$ for $k-2\le r\le 2k-3$ and $k\ge3$, and $4$ for $r=k-3$, and that it lies in $[4,k-r+1]$ for $3\le r\le k-4$ (their Theorems~1 and~4). For $r=2$ their Theorem~6 states
\begin{equation}\label{eq:lptv}
\diam(\SG(2k+2,k))=\Big\lfloor\frac{3k}{4}\Big\rfloor+(k\bmod 2)\qquad(k\ge3);
\end{equation}
their Theorem~1 quotes this for $k\ge6$. They also conjectured that $\diam(\SG(2k+r,k))$ is non-increasing in $r$ for $r\ge1$ (their Conjecture~1) and that
\begin{equation}\label{eq:conj2}
\diam(\SG(2k+r,k))-\diam(\SG(2k+r+1,k))\in\{0,1\}\qquad\text{for }2\le r\le k-2
\end{equation}
(their Conjecture~2).\footnote{Theorem, table and conjecture numbers of~\cite{LPTV} refer to arXiv:2112.01884v2, where both conjectures are stated in Section~4. In the journal version Theorem~6 is numbered Theorem~5, and Theorem~1, as shown on the publisher's abstract page, gives the same value~\eqref{eq:lptv} for $r=2$.}

\begin{theorem}\label{thm:main}
For every $k\ge1$,
\[
\diam(\SG(2k+2,k))=\Big\lceil\frac{3k}{4}\Big\rceil .
\]
\end{theorem}

The right-hand sides of~\eqref{eq:lptv} and of Theorem~\ref{thm:main} agree when $k$ is odd or divisible by $4$, and the value in~\eqref{eq:lptv} is one less when $k\equiv2\pmod4$. For instance $\diam(\SG(14,6))=5$, whereas~\cite[Table~1]{LPTV} lists $4$: the vertices $\{1,3,5,7,9,12\}$ and $\{2,4,7,9,11,14\}$ are at distance $5$. Our next result is Conjecture~1 of~\cite{LPTV}.

\begin{theorem}\label{thm:mono}
For all $k\ge1$ and $n\ge2k+1$, $\diam(\SG(n+1,k))\le\diam(\SG(n,k))$.
\end{theorem}

The condition $n\ge2k+1$ is needed for $k\ge2$, since $\SG(2k,k)$ is a single edge. The results of~\cite{LPTV} imply the conjecture for $k\le7$ (their Table~1; with the value $\diam(\SG(14,6))=5$ in place of their $4$, the row $k=6$ is still non-increasing), and for $n=2k+r$ with $r\ge k-4$: by their Corollary~4 the diameter is at least $4$ for $2\le r\le k-3$ and equals $4$ for $r=k-3$, and by their Theorems~2 and~3 it equals $3$ for $k-2\le r\le2k-3$ (if $k\ge3$) and $2$ for $r\ge 2k-2$ (if $k\ge2$). Version~2 of this note\footnote{All versions: \url{https://doi.org/10.5281/zenodo.25545047}.} proved the conjecture for $r\le2$ and for $r\ge(k-4)/3$, by a longer argument.

For $r=3$ we find the exact diameter. It was conjectured in version~2, on the basis of computations.

\begin{theorem}\label{thm:three}
For every $k\ge1$, $\diam(\SG(2k+3,k))=3\lfloor k/5\rfloor+\min\{k\bmod5,\,3\}$.
\end{theorem}

In~\cite[Section~4]{LPTV} the authors ask for a lower bound on $\diam(\SG(2k+r,k))$ for $3\le r\le k-4$ that depends on $k$.

\begin{theorem}\label{thm:lower}
For all $k\ge1$ and $r\ge1$,
\[
\diam(\SG(2k+r,k))\ge2\Big\lfloor\frac{k-1}{r+1}\Big\rfloor+1 .
\]
\end{theorem}

The diameter of the Kneser graph $\KG(2k+r,k)$ is $\lceil(k-1)/r\rceil+1$ by a theorem of Valencia-Pabon and Vera~\cite{VPV}, and this is also a lower bound for $\diam(\SG(2k+r,k))$ (Proposition~\ref{prop:kneser}). In Section~\ref{sec:bounds} we prove the upper bound $\diam(\SG(2k+r,k))\le\lceil k/\lfloor r/2\rfloor\rceil+1$ for $r\ge2$ (Theorem~\ref{thm:upper}). With Theorem~\ref{thm:lower} it gives
\begin{equation}\label{eq:both}
\frac{2k}{r+1}-1\le\diam(\SG(2k+r,k))<\frac{2k}{r-1}+2\qquad\text{for all }r\ge2 .
\end{equation}
So if $r$ and $k/r$ tend to infinity, the diameter of $\SG(2k+r,k)$ is $(2+o(1))k/r$, asymptotically twice the diameter of $\KG(2k+r,k)$. Together with the lower bound $4$ of~\cite{LPTV}, the upper bound shows that the diameter is $4$ for $2\lceil k/3\rceil\le r\le k-3$ (Corollary~\ref{cor:four}), which was known only for $r=k-3$. Theorems~\ref{thm:main} and~\ref{thm:three} disprove~\eqref{eq:conj2} for $r=2$ and all $k\ge14$, and the difference in~\eqref{eq:conj2} is unbounded (Corollary~\ref{cor:conj2}). In Section~\ref{sec:data} we also give exact diameters for $3\le r\le7$ and many $k$.

The proof of Theorem~\ref{thm:main} in Sections~\ref{sec:drum} and~\ref{sec:proof} uses the description of $\SG(2k+2,k)$ as a reduced drum due to Simonyi and Tardos~\cite{ST20}. The proofs of Theorems~\ref{thm:mono}, \ref{thm:three} and~\ref{thm:lower} use the edges of the cycle that a vertex does not meet. We take the ground set of $\SG(N,k)$ to be the vertex set $\Z_N$ of the cycle $C_N$, and we call an edge of $C_N$ \emph{free} for a set $A\subseteq\Z_N$ if neither of its ends lies in $A$.

The proof of Theorem~\ref{thm:mono} is in Section~\ref{sec:mono}. Let $D=\diam(\SG(n,k))$, and let $A$ and $B$ be vertices of $\SG(n+1,k)$. If we contract an edge that is free for $A$, then $A$ becomes a vertex of $\SG(n,k)$. If the same edge is free for $A$ and for $B$, then a walk in $\SG(n,k)$ between the images can be lifted to $\SG(n+1,k)$, because splitting a vertex of the cycle $C_n$ into two gives a homomorphism $\SG(n,k)\to\SG(n+1,k)$. A related homomorphism, into the graph of the independent $k$-sets of a cycle with two chords, is due to Arana, Haxell, Kaiser and Stehl\'ik~\cite[Lemma~4.1]{AHKS}, who use it for lower bounds on chromatic numbers. We observe that the vertex that is split may move by one position in each step of the walk. So the distance of $A$ and $B$ is at most $D$ whenever there are free edges of $A$ and of $B$ at cyclic distance at most $D-1$ on $C_{n+1}$. We show that otherwise the distance of $A$ and $B$ in $\SG(n+1,k)$ equals their distance in $\KG(n+1,k)$, which is at most $D$.

Theorem~\ref{thm:lower} is proved in Section~\ref{sec:lower}. For two consecutive vertices of a walk, either the free edges of one arise from those of the other by moving each of them by one position, or each of the two vertices has two free edges that share a vertex of the cycle. This gives a lower bound for the distance of two vertices in terms of their free edges, and we apply it to a vertex whose free edges are evenly spaced except for one longer gap, and to a translate of it. For $r=3$ the same idea gives a formula for the distance of any two vertices (Proposition~\ref{prop:dist3}). In Section~\ref{sec:three} we derive it and maximize it over all pairs of vertices, which proves Theorem~\ref{thm:three}.

\section{The drum model}\label{sec:drum}

We use the following description in the form of Simonyi and Tardos~\cite[Theorem~4]{ST20}, who point to earlier versions by Braun and by Li. Let $h\ge2$ and let $m=2h$. The \emph{drum} $D_h$ has vertex set $[h]\times\mathbb{Z}_{m}$; its edges are the edges of the Cartesian product $P_h\,\square\,C_m$, that is, $(i,j)(i,j\pm1)$ and $(i,j)(i\pm1,j)$, together with all pairs $(i,j)(i,j')$ with $i\in\{1,h\}$ and $j-j'$ odd. The map $\gamma(i,j)=(h+1-i,\,j+h)$ is an automorphism of $D_h$ of order two without fixed points, and $u$ and $\gamma(u)$ are never adjacent. The \emph{reduced drum} $D'_h$ is the quotient graph: its vertices are the pairs $\{u,\gamma(u)\}$, two pairs being adjacent when some of their representatives are.

\begin{theorem}[{\cite[Theorem~4]{ST20}}]\label{thm:st}
For $k\ge1$, $\SG(2k+2,k)$ is isomorphic to $D'_{k+1}$.
\end{theorem}

Since $m$ is even, the parity of a column $j\in\mathbb{Z}_m$ is well defined. For $j,j'\in\mathbb{Z}_m$ let $\Delta(j,j')\in[0,h]$ be their distance in $C_m$, and put $\beta(0)=0$, $\beta(x)=1$ for odd $x$ and $\beta(x)=2$ for even $x>0$.

\begin{lemma}\label{lem:drum}
Let $u=(i,j)$ and $v=(i',j')$ be vertices of $D_h$ and $\Delta=\Delta(j,j')$. Then
\[
d_{D_h}(u,v)=\min\bigl\{\,|i-i'|+\Delta,\ \ (i-1)+(i'-1)+\beta(\Delta),\ \ (h-i)+(h-i')+\beta(\Delta)\,\bigr\}.
\]
\end{lemma}

\begin{proof}
Each term is the length of a path: a path in $P_h\,\square\, C_m$; a path that goes down to layer $1$, makes $\beta(\Delta)$ moves inside layer $1$ (one edge joining columns of different parity, or two edges), and goes up; and the analogous path through layer $h$.

Conversely, let $P$ be a shortest $u$--$v$ path. Call the edges inside layer $1$ or layer $h$ joining columns at distance at least $2$ \emph{long edges}. If $P$ has no long edge, it is a path in $P_h\,\square\,C_m$ and has length at least $|i-i'|+\Delta$.

Suppose that $P$ has a long edge in layer $1$ but none in layer $h$. Let $x=(1,j_1)$ and $y=(1,j_2)$ be the first and the last vertex of $P$ in layer $1$. The segments of $P$ from $u$ to $x$ and from $y$ to $v$ contain no long edge, so their lengths are at least $(i-1)+\Delta(j,j_1)$ and $(i'-1)+\Delta(j_2,j')$. The segment from $x$ to $y$ has length at least $d(x,y)=\beta(\Delta(j_1,j_2))$, because every edge inside layer $1$ joins columns of different parity and every other edge leaves the layer. Finally
\[
\Delta(j,j_1)+\beta(\Delta(j_1,j_2))+\Delta(j_2,j')\ \ge\ \beta(\Delta(j,j')).
\]
Indeed, if $j_1=j$ and $j_2=j'$ there is equality. If exactly one of $\Delta(j,j_1)$ and $\Delta(j_2,j')$ equals $1$ and the other is $0$, the left-hand side is at least $1$, which suffices unless $\Delta(j,j')$ is even and positive; in that case $j_1-j_2$ is odd, so $\beta(\Delta(j_1,j_2))=1$ and the left-hand side is at least $2$. In the remaining cases the two outer terms already sum to at least $2\ge\beta$. Hence $P$ has length at least $(i-1)+(i'-1)+\beta(\Delta)$. The case of a long edge in layer $h$ but not in layer $1$ is symmetric.

If $P$ has long edges in both layers, it meets both layers. If it meets layer $1$ first, its vertical moves number at least $(i-1)+(h-1)+(h-i')$, and it has at least two non-vertical moves, so its length is at least $(i-1)+(i'-1)+2+2(h-i')\ge (i-1)+(i'-1)+\beta(\Delta)$. The other order gives at least $(h-i)+(h-i')+\beta(\Delta)$.
\end{proof}

Since every edge of $D'_h$ lifts to an edge of $D_h$ starting at any prescribed representative (apply $\gamma$ if necessary), and every path of $D_h$ projects to a walk of $D'_h$, the distance in $D'_h$ between the vertices represented by $u$ and $v$ is
\begin{equation}\label{eq:quot}
d'(u,v)=\min\{d_{D_h}(u,v),\,d_{D_h}(u,\gamma(v))\}.
\end{equation}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Let $h=k+1$. For $u=(i,j)$ and $v=(i',j')$ put $a=|i-i'|$, $t=|i+i'-h-1|$ and $\Delta=\Delta(j,j')$. Then $\min\{i+i'-2,\,2h-i-i'\}=h-1-t$, and $\gamma(v)=(h+1-i',j'+h)$ has $|i-(h+1-i')|=t$, $|i+(h+1-i')-h-1|=a$ and $\Delta(j,j'+h)=h-\Delta$. By Lemma~\ref{lem:drum} and~\eqref{eq:quot},
\[
d'(u,v)=\min\{X_1,X_2,X_3,X_4\},
\]
\[
X_1=a+\Delta,\quad X_2=h-1-t+\beta(\Delta),\quad X_3=t+h-\Delta,\quad X_4=h-1-a+\beta(h-\Delta).
\]
The triples $(a,t,\Delta)$ that occur are exactly the integer triples with $a,t\ge0$, $a+t\le h-1$, $a+t\equiv h+1\pmod2$ and $0\le\Delta\le h$: given such a triple, take $i=(h+1+t+a)/2$, $i'=(h+1+t-a)/2$, $j=0$ and $j'=\Delta$. By Theorem~\ref{thm:st}, $\diam(\SG(2k+2,k))$ is the maximum of $\min_\ell X_\ell$ over these triples.

\emph{Upper bound.} We have
\[
X_1+X_2+X_3+X_4=3h-2+B,\qquad B=\beta(\Delta)+\beta(h-\Delta).
\]
If $\Delta\in\{0,h\}$ then $B=\beta(h)\le2$. If $0<\Delta<h$ and $h$ is odd, exactly one of $\Delta,h-\Delta$ is odd and $B=3$; if $0<\Delta<h$ and $h$ is even, $B\in\{2,4\}$. Moreover, $X_2=X_3$ means $2t=\Delta+\beta(\Delta)-1$, which is impossible when $0<\Delta<h$, since the right-hand side is then odd. Let $R=\min_\ell X_\ell$, so $4R\le 3h-2+B$.
\begin{itemize}
\item $k\equiv2\pmod4$: $h$ is odd, $4R\le3h+1=3k+4$, so $R\le\lfloor3k/4\rfloor+1=\lceil3k/4\rceil$.
\item $k\equiv3\pmod4$: $4R\le3h+2=3k+5$, so $R\le\lceil3k/4\rceil$.
\item $k=4q$: $h$ is odd and $4R\le12q+4$. Equality would force $B=3$, hence $0<\Delta<h$, and $X_1=X_2=X_3=X_4$, in particular $X_2=X_3$, which is impossible. So $R\le3q$.
\item $k=4q+1$: $h$ is even. If $R\ge3q+2$, then $12q+8\le4R\le12q+4+B$ forces $B=4$, hence $0<\Delta<h$, and equality throughout, in particular $X_2=X_3$, which is impossible. So $R\le3q+1$.
\end{itemize}
In all cases $R\le\lceil3k/4\rceil$.

\emph{Lower bound.} The following admissible triples give $R=\lceil3k/4\rceil$:
\begin{center}
\begin{tabular}{@{}lllll@{}}
\toprule
$k$ & $(a,t,\Delta)$ & $(X_1,X_2,X_3,X_4)$ & $R$\\
\midrule
$4q$ $(q\ge1)$ & $(q,\,q,\,2q)$ & $(3q,\,3q+2,\,3q+1,\,3q+1)$ & $3q$\\
$4q+1$ & $(q,\,q+1,\,2q+1)$ & $(3q+1,\,3q+1,\,3q+2,\,3q+2)$ & $3q+1$\\
$4q+2$ & $(q+1,\,q+1,\,2q+1)$ & $(3q+2,\,3q+2,\,3q+3,\,3q+3)$ & $3q+2$\\
$4q+3$ & $(q+1,\,q+2,\,2q+2)$ & $(3q+3,\,3q+3,\,3q+4,\,3q+4)$ & $3q+3$\\
\bottomrule
\end{tabular}
\end{center}
Each triple satisfies $a+t\le h-1$ and $a+t\equiv h+1\pmod 2$. This proves Theorem~\ref{thm:main}. \qed

\begin{remark}
For $k=4q+2$ the third row gives two vertices at distance $3q+2=\lfloor3k/4\rfloor+1$, one more than~\eqref{eq:lptv}. By computer we checked Lemma~\ref{lem:drum} against breadth-first search in $D_h$ for $3\le h\le 23$, the maximum in Section~\ref{sec:proof} against $\lceil 3k/4\rceil$ for $k\le150$, and the value $\lceil 3k/4\rceil$ against the diameters of $\SG(2k+2,k)$ for $6\le k\le22$ computed by breadth-first search (Section~\ref{sec:data}).
\end{remark}

\section{Bounds for all \texorpdfstring{$r$}{r}}\label{sec:bounds}

A lower bound of order $k/r$ follows at once from the diameter of Kneser graphs, and we prove an upper bound of the same order. Theorem~\ref{thm:lower}, which gives a better lower bound if $r\ge2$ and $k/r$ is large, is proved in Section~\ref{sec:lower}.

\begin{proposition}\label{prop:kneser}
For all $k\ge2$ and $r\ge1$, $\diam(\SG(2k+r,k))\ge\lceil (k-1)/r\rceil+1$.
\end{proposition}

\begin{proof}
If $r\ge k-1$ the bound is $2$, and two vertices sharing an element are not adjacent. Let $r\le k-2$. As $\SG(n,k)$ is an induced subgraph of $\KG(n,k)$, distances in $\SG(n,k)$ are at least those in $\KG(n,k)$. Valencia-Pabon and Vera~\cite{VPV} showed that two vertices of $\KG(2k+r,k)$ sharing $s\ge1$ elements are at distance $\min\{2\lceil (k-s)/r\rceil,\,2\lceil s/r\rceil+1\}$ (their Lemma~2), and that the largest of these values for $1\le s\le k-1$, the diameter of $\KG(2k+r,k)$, is $\lceil (k-1)/r\rceil+1$ (their Theorem~1). For each such $s$ the sets $\{1,3,\dots,2k-1\}$ and $\{1,3,\dots,2s-1\}\cup\{2s+2,2s+4,\dots,2k\}$ are vertices of $\SG(2k+r,k)$ sharing exactly $s$ elements.
\end{proof}

For $r=1$ this gives the exact value $k$, and it exceeds the lower bound $4$ of~\cite{LPTV} when $k\ge 3r+2$.

\subsection*{Upper bound}
Let $r\ge2$, $n=2k+r$ and $m=\lfloor r/2\rfloor$. We take $\{0,1,\dots,n-1\}$, in this cyclic order, as the ground set of $\SG(n,k)$, and write $\mathcal{E}$ and $\mathcal{O}$ for the sets of its even and of its odd elements. If $n$ is even, both are independent sets of $C_n$ with $k+m$ elements. If $n$ is odd, then $n=2k+2m+1$; the set $\mathcal{O}$ is independent with $k+m$ elements, and $\mathcal{E}$ has $k+m+1$ elements, of which only $0$ and $n-1$ are adjacent.

\begin{lemma}\label{lem:parity}
Let $\{P,Q\}=\{\mathcal{E},\mathcal{O}\}$. Every vertex $u$ of $\SG(n,k)$ has a neighbour $w$ with $|w\cap Q|\le\max\{0,|u\cap P|-m\}$.
\end{lemma}

\begin{proof}
Let $B=u\cap P$ and $b=|B|$, so $|u\cap Q|=k-b$. Let $F$ be the set of elements of $Q$ that are adjacent in $C_n$ to an element of $B$, and $I\subseteq F$ the set of elements of $Q$ whose two neighbours both lie in $B$. As $u$ is independent, $F\cap u=\emptyset$. No element of $I$ has a neighbour in $P\setminus B$.

Let $r$ be even. Then the two neighbours of each element of one class lie in the other class, and counting the adjacent pairs in $B\times Q$ gives $|F|+|I|=2b$. Since $|F|\le(k+m)-(k-b)=b+m$, we get $|I|\ge b-m$. Let $w$ consist of $\max\{0,b-m\}$ elements of $I$ and of elements of $P\setminus B$, $k$ elements in total; this is possible as $|P\setminus B|=k+m-b$. Then $w$ is independent and disjoint from $u$.

Let $r$ be odd. Then $0$ and $n-1$ have one neighbour in $\mathcal{O}$ each, and every other element has both neighbours in the other class. The vertex $u$ contains at most one of $0$ and $n-1$.

Suppose first that $P=\mathcal{O}$. Again $|F|+|I|=2b$, and $I$ contains neither $0$ nor $n-1$. If $F$ contains neither $0$ nor $n-1$, then one of them lies neither in $F$ nor in $u$, so $|F|\le(k+m+1)-(k-b)-1=b+m$ and $|I|\ge b-m$; put $I'=I$. Otherwise $|F|\le b+m+1$ and $|I|\ge b-m-1$; put $I'=I\cup\{z\}$ with $z\in F\cap\{0,n-1\}$. In both cases $|I'|\ge b-m$, the set $I'\subseteq F$ is independent, and none of its elements has a neighbour in $\mathcal{O}\setminus B$. As $|\mathcal{O}\setminus B|=k+m-b$, we can take $\max\{0,b-m\}$ elements of $I'$ and elements of $\mathcal{O}\setminus B$, $k$ in total, to form $w$.

Suppose now that $P=\mathcal{E}$, and let $e=|B\cap\{0,n-1\}|\in\{0,1\}$. Then $|F|+|I|=2b-e$ and $|F|\le(k+m)-(k-b)=b+m$, so $|I|\ge b-m-e$. Let $R=\mathcal{E}\setminus B$ if $e=1$, and $R=\mathcal{E}\setminus(B\cup\{n-1\})$ if $e=0$. Then $R$ is independent and $|R|=k+m-b+e$, so we can take $\max\{0,b-m-e\}$ elements of $I$ and elements of $R$, $k$ in total, to form $w$.
\end{proof}

\begin{theorem}\label{thm:upper}
For all $k\ge1$ and $r\ge2$,
\[
\diam(\SG(2k+r,k))\le\Big\lceil\frac{k}{\lfloor r/2\rfloor}\Big\rceil+1 .
\]
\end{theorem}

\begin{proof}
Let $T=\lceil k/m\rceil-1$, so $k\le(T+1)m$, and let $u$ and $v$ be vertices. The numbers $|u\cap\mathcal{E}|+|v\cap\mathcal{E}|$ and $|u\cap\mathcal{O}|+|v\cap\mathcal{O}|$ add up to $2k$, and so do $|u\cap\mathcal{E}|+|v\cap\mathcal{O}|$ and $|u\cap\mathcal{O}|+|v\cap\mathcal{E}|$. Hence there are classes $P_u,P_v\in\{\mathcal{E},\mathcal{O}\}$, equal if $T$ is even and different if $T$ is odd, such that $x=|u\cap P_u|$ and $y=|v\cap P_v|$ satisfy $x+y\le k$.

Let $s=\min\{T,\lfloor x/m\rfloor\}$ and $t=T-s$. Apply Lemma~\ref{lem:parity} $s$ times, starting from $u$ with $P=P_u$ and exchanging the two classes after each step, and in the same way $t$ times, starting from $v$ with $P=P_v$. This leads to vertices $u'$ and $v'$ with $d(u,u')\le s$ and $d(v,v')\le t$. As $s+t=T$, there is a class $P$, the same for $u'$ and $v'$, with $|u'\cap P|\le x-sm$ and $|v'\cap P|\le\max\{0,y-tm\}$. By the choice of $s$, and since $x\le k\le(T+1)m$, we have $0\le x-sm\le m$. Moreover $(x-sm)+(y-tm)\le k-Tm\le m$. So $|u'\cap P|+|v'\cap P|\le m$.

The set $P$, without $n-1$ if $n$ is odd and $P=\mathcal{E}$, is independent and has $k+m$ elements. So it contains $k$ elements outside $u'\cup v'$, and these form a common neighbour of $u'$ and $v'$. Therefore $d(u,v)\le s+2+t=\lceil k/m\rceil+1$.
\end{proof}

In particular, the diameter is less than $2k/r+2$ for even $r$ and less than $2k/(r-1)+2$ for odd $r$, and so less than $3k/r+2$ for every $r\ge2$. With Proposition~\ref{prop:kneser} this gives $\diam(\SG(2k+r,k))=\Theta(k/r)$ uniformly in $2\le r\le k$, and by Theorem~\ref{thm:lower} the upper bound is asymptotically sharp if $r$ and $k/r$ tend to infinity.

\begin{corollary}\label{cor:four}
If $2\lceil k/3\rceil\le r\le k-3$, then $\diam(\SG(2k+r,k))=4$.
\end{corollary}

\begin{proof}
Since $\lfloor r/2\rfloor\ge\lceil k/3\rceil\ge k/3$, the bound of Theorem~\ref{thm:upper} is at most $4$. As $2\le r\le k-3$, the diameter is at least $4$ by~\cite[Corollary~4]{LPTV}.
\end{proof}

\section{Monotonicity}\label{sec:mono}

In this section we prove Theorem~\ref{thm:mono}.

\subsection*{Distances in Kneser graphs}

Let $N=2k+\rho$ with $\rho\ge1$. In the proof of Theorem~\ref{thm:mono} we shall have $N=n+1$ and $\rho=r+1$, where $n=2k+r$. For two sets $A,B\subseteq\Z_N$ and an integer $T\ge0$ let $M_T(A,B)$ be the symmetric difference of $A$ and $B$ if $T$ is even, and its complement in $\Z_N$ if $T$ is odd. If $A$ and $B$ have $k$ elements and $m=|A\cap B|$, then
\begin{equation}\label{eq:size}
|M_T(A,B)|=2(k-m)\ \text{ for even }T,\qquad |M_T(A,B)|=2m+\rho\ \text{ for odd }T.
\end{equation}
Let $A$ be a $k$-subset of $\Z_N$ and $X$ a set of $\rho$ elements outside $A$. Then $A_X=\Z_N\setminus(A\cup X)$ has $k$ elements and is adjacent to $A$ in $\KG(N,k)$, and all neighbours of $A$ are of this form. An element outside $X$ lies in exactly one of $A$ and $A_X$, and an element of $X$ lies in neither of them. As $T$ and $T-1$ have different parity, we get for every $B\subseteq\Z_N$ and $T\ge1$
\begin{equation}\label{eq:step}
M_{T-1}(A_X,B)=M_T(A,B)\sd X .
\end{equation}

\begin{lemma}\label{lem:kneser}
The distance of two vertices $A,B$ of $\KG(2k+\rho,k)$ is the least integer $T\ge0$ with $|M_T(A,B)|\le\rho T$.
\end{lemma}

By~\eqref{eq:size} this means that the distance of $A\ne B$ is $\min\{2\lceil(k-m)/\rho\rceil,\,2\lceil m/\rho\rceil+1\}$. This formula is due to Valencia-Pabon and Vera~\cite[Lemma~2]{VPV}, who state it for $\rho<k-1$. We include a proof, since the proof of Proposition~\ref{prop:far} is a refinement of it.

\begin{proof}
If there is a walk of length $T$ from $A$ to $B$, then repeated use of~\eqref{eq:step} shows that $M_T(A,B)$ is the symmetric difference of $M_0(B,B)=\emptyset$ and of $T$ sets with $\rho$ elements each, so $|M_T(A,B)|\le\rho T$. Conversely, let $T$ be the least integer with $|M_T(A,B)|\le\rho T$. We show by induction on $T$ that the distance of $A$ and $B$ is at most $T$. If $T=0$, then $A=B$. If $T=1$, then $m=0$. If $T=2$, then $k-m\le\rho$, so there are $N-(2k-m)=\rho+m\ge k$ elements outside $A\cup B$, and $A$ and $B$ have a common neighbour. Let $T\ge3$. The set $M_T(A,B)\setminus A$ has at least $\rho$ elements: for odd $T$ it is the complement of $A\cup B$, which has $\rho+m$ elements, and for even $T$ it is $B\setminus A$, which has $k-m=\frac12|M_2(A,B)|>\rho$ elements, since $T>2$. Let $X\subseteq M_T(A,B)\setminus A$ with $|X|=\rho$. By~\eqref{eq:step}, $|M_{T-1}(A_X,B)|=|M_T(A,B)|-\rho\le\rho(T-1)$. By induction, the distance of $A_X$ and $B$ is at most $T-1$, and the distance of $A$ and $B$ is at most $T$.
\end{proof}

\begin{lemma}\label{lem:compare}
Let $r\ge1$ and let $A\ne B$ be vertices of $\KG(2k+r+1,k)$. Then the distance of $A$ and $B$ in $\KG(2k+r+1,k)$ is at most the diameter of $\SG(2k+r,k)$.
\end{lemma}

\begin{proof}
Let $m=|A\cap B|\le k-1$. By Lemma~\ref{lem:kneser} and~\eqref{eq:size}, the distance of two $k$-sets with $m$ common elements in $\KG(2k+\rho,k)$ is the least integer $T\ge1$ such that $T$ is even and $2(k-m)\le\rho T$, or $T$ is odd and $2m\le\rho(T-1)$. These conditions become weaker when $\rho$ increases, so the distance does not increase with $\rho$. The sets $\{1,3,\dots,2k-1\}$ and $\{1,3,\dots,2m-1\}\cup\{2m+2,2m+4,\dots,2k\}$ are vertices of $\SG(2k+r,k)$ with $m$ common elements. Their distance in $\SG(2k+r,k)$ is at least their distance in $\KG(2k+r,k)$, since $\SG(2k+r,k)$ is an induced subgraph, and this is at least the distance of $A$ and $B$ in $\KG(2k+r+1,k)$.
\end{proof}

\subsection*{Moving the split vertex}

Let $C_N$ be the cycle with vertex set $\Z_N$ and edges $\{v,v+1\}$. The vertices of $\SG(N,k)$ are the independent $k$-sets of $C_N$. An edge of $C_N$ is \emph{free} for a set $A$ if neither of its ends lies in $A$. The cyclic distance of the edges $\{v,v+1\}$ and $\{w,w+1\}$ is the distance of $v$ and $w$ in the cycle; it is $0$ if the edges are equal.

\begin{lemma}\label{lem:split}
Let $n\ge2k+1$, let $\SG(n,k)$ be connected with diameter $D$, and let $A$ and $B$ be vertices of $\SG(n+1,k)$. If there are an edge free for $A$ and an edge free for $B$ at cyclic distance at most $D-1$, then $A$ and $B$ have distance at most $D$ in $\SG(n+1,k)$.
\end{lemma}

\begin{proof}
We take $\{0,\dots,n-1\}$ and $\{0,\dots,n\}$, in this cyclic order, as the vertex sets of $C_n$ and $C_{n+1}$. For $0\le v\le n-1$ let $\sigma_v(w)=w$ if $w<v$ and $\sigma_v(w)=w+1$ if $w\ge v$. This map from the vertices of $C_n$ to those of $C_{n+1}$ is injective, it does not take the value $v$, and it maps independent sets of $C_n$ to independent sets of $C_{n+1}$. Let $X$ and $Y$ be disjoint subsets of $\{0,\dots,n-1\}$. Then
\begin{equation}\label{eq:lift}
\sigma_v(X)\cap\sigma_v(Y)=\emptyset\quad\text{and}\quad\sigma_v(X)\cap\sigma_{v+1}(Y)=\emptyset,
\end{equation}
the second for $v\le n-2$. The first statement holds because $\sigma_v$ is injective. For the second, note that $\sigma_v$ and $\sigma_{v+1}$ differ only at $v$. If $w\in X$ and $w\ne v$, then $\sigma_v(w)=\sigma_{v+1}(w)$ is not in $\sigma_{v+1}(Y)$, since $w\notin Y$. And $\sigma_v(v)=v+1$ is not a value of $\sigma_{v+1}$.

By symmetry we may assume that the edge $\{0,1\}$ is free for $A$ and that the edge $\{\ell,\ell+1\}$ is free for $B$, where $\ell\le D-1$ and $\ell\le(n+1)/2\le n-1$. Then $A=\sigma_0(A_0)$ and $B=\sigma_\ell(B_0)$ for vertices $A_0$ and $B_0$ of $\SG(n,k)$ with $0\notin A_0$ and $\ell\notin B_0$. A walk from $A_0$ to $B_0$ can be made longer by $2$ by going back and forth at its end. So there is a walk $A_0=X_0,X_1,\dots,X_L=B_0$ in $\SG(n,k)$ with $L\in\{D-1,D\}$, and hence $L\ge\ell$. Let $v_t=\min\{t,\ell\}$. By~\eqref{eq:lift}, $\sigma_{v_0}(X_0),\sigma_{v_1}(X_1),\dots,\sigma_{v_L}(X_L)$ is a walk in $\SG(n+1,k)$. It leads from $\sigma_0(A_0)=A$ to $\sigma_\ell(B_0)=B$ and has length $L\le D$.
\end{proof}

\subsection*{Vertices whose distance is that in the Kneser graph}

In this subsection $A$ and $B$ are different vertices of $\SG(N,k)$, where $N=2k+\rho$ and $\rho\ge1$, such that no edge of $C_N$ is free for both. As $A$ is independent, it meets exactly $2k$ edges of $C_N$, so exactly $\rho$ edges are free for $A$, and in the same way $\rho$ edges are free for $B$. A vertex of $C_N$ has type $\ta$ if it lies in $A$ only, $\tb$ if it lies in $B$ only, $\tw$ if it lies in both, and $\tn$ if it lies in neither. Two consecutive vertices do not both lie in $A$ and do not both lie in $B$, and by our assumption they are not both of type $\tn$. So the types of two consecutive vertices are $\ta\tb$, $\tn\tw$, $\tn\ta$ or $\tn\tb$ in some order. The edges with types $\tn\ta$ are those free for $B$, and the edges with types $\tn\tb$ are those free for $A$.

Let $T\ge1$ and $M=M_T(A,B)$. If $T$ is even, $M$ consists of the vertices of types $\ta$ and $\tb$, and if $T$ is odd, of those of types $\tn$ and $\tw$. In both cases an edge of $C_N$ has exactly one end in $M$ if and only if it is free for $A$ or for $B$. There are $2\rho$ such edges, so $M$ is the union of $\rho$ disjoint \emph{arcs}, that is, maximal sets of consecutive vertices in $M$. An arc of $M$ has two sides; we call a side an $A$-side or a $B$-side if the edge that leaves the arc on this side is free for $A$ or for $B$, respectively. The vertex of the arc on this edge is the \emph{last vertex} on this side. An arc is an $AA$-, $BB$- or $AB$-arc according to its two sides. As there are $\rho$ $A$-sides and $\rho$ $B$-sides, the numbers of $AA$-arcs and of $BB$-arcs are equal.

Along an arc of $M$ the types $\ta,\tb$ alternate if $T$ is even, and the types $\tn,\tw$ alternate if $T$ is odd. The last vertex on an $A$-side has type $\tb$ if $T$ is even and type $\tn$ if $T$ is odd; the last vertex on a $B$-side has type $\ta$ or $\tn$, respectively. So $AA$-arcs and $BB$-arcs have an odd number of vertices, and the number of vertices of an $AB$-arc is congruent to $T$ modulo $2$.

\begin{proposition}\label{prop:far}
Let $T$ be the distance of $A$ and $B$ in $\KG(N,k)$. If no edge of $C_N$ is free for both $A$ and $B$, and every $AB$-arc of $M_T(A,B)$ has at least $T$ vertices, then the distance of $A$ and $B$ in $\SG(N,k)$ is also $T$.
\end{proposition}

\begin{proof}
Since $\SG(N,k)$ is an induced subgraph of $\KG(N,k)$, it suffices to find a walk of length $T$ in $\SG(N,k)$. We use induction on $T$. If $T=1$, then $A$ and $B$ are adjacent. If $T=2$, then there are at least $k$ vertices of type $\tn$, as in the proof of Lemma~\ref{lem:kneser}. No two of them are consecutive, so any $k$ of them form a common neighbour of $A$ and $B$ in $\SG(N,k)$.

Let $T\ge3$ and $M=M_T(A,B)$. Let $X$ be a set of $\rho$ vertices outside $A$ that contains an end of every edge that is free for $A$. Then the $k$-set $A_X=\Z_N\setminus(A\cup X)$ is independent, because two consecutive vertices outside $A$ form an edge that is free for $A$. So $A_X$ is a neighbour of $A$ in $\SG(N,k)$. We choose $X$ such that the pair $(A_X,B)$ satisfies the assumptions of the proposition with $T-1$ in place of $T$.

\smallskip\noindent\emph{The choice of $X$.} First, $X$ contains the last vertex on every $A$-side of an arc of $M$. These vertices lie outside $A$, and every edge that is free for $A$ has one of them as an end. Different $A$-sides have different last vertices, except for the two sides of an $AA$-arc that consists of a single vertex. So these are $\rho-u$ vertices, where $u$ is the number of $AA$-arcs with only one vertex.

Secondly, call a vertex $x\in M\setminus A$ a \emph{slot} if it is not the last vertex on an $A$-side and if, for every $B$-side of its arc, there are at least $T-1$ vertices of the arc between $x$ and this side, $x$ not included. We number the vertices of an arc by $1,\dots,\ell$, starting at an $A$-side if there is one. In $AA$- and $AB$-arcs the vertices outside $A$ are those with odd numbers, and in $BB$-arcs those whose number is congruent to $T$ modulo $2$. So the slots are
\begin{itemize}
\item the vertices $3,5,\dots,\ell-T+1$ of an $AB$-arc; their number is $(\ell-T)/2$;
\item the vertices $3,5,\dots,\ell-2$ of an $AA$-arc with $\ell\ge3$; their number is $(\ell-3)/2$;
\item the vertices $T,T+2,\dots,\ell-T+1$ of a $BB$-arc with $\ell\ge2T-1$; their number is $(\ell-2T+3)/2$. There are none if $\ell\le2T-3$, and then $(\ell-2T+3)/2\le0$.
\end{itemize}
Let $c$ be the number of $AA$-arcs, which is also the number of $BB$-arcs. The formula $(\ell-3)/2$ gives $-1$ for each of the $u$ $AA$-arcs with $\ell=1$. Summing over all arcs we see that the number of slots is at least
\[
u+\tfrac12\bigl(|M|-(\rho-2c)T-3c-(2T-3)c\bigr)=u-w,\qquad\text{where } w=\tfrac12\bigl(\rho T-|M|\bigr).
\]
By Lemma~\ref{lem:kneser}, $w\ge0$. If there are at least $u$ slots, we put $u$ of them into $X$. Otherwise we put all slots into $X$ and add at most $w$ \emph{spare} vertices, to be defined next, such that $|X|=\rho$.

If $T$ is odd, the spare vertices are the vertices of type $\tb$. If $T$ is even, they are the vertices of type $\tn$ that are not on an edge free for $B$. They lie outside $A$ and outside $M$, and we claim that there are at least $u$ of them. If $T$ is odd and $v$ is the only vertex of an $AA$-arc, then $v$ has type $\tn$ and the edge $\{v,v+1\}$ is free for $A$, so $v+1$ has type $\tb$; different arcs give different vertices $v+1$. Let $T$ be even, so $T\ge4$, and let $m=|A\cap B|$. By the minimality of $T$ in Lemma~\ref{lem:kneser}, $2m+\rho=|M_{T-1}(A,B)|>\rho(T-1)$, and so $m>\rho$. There are $N-2k+m=\rho+m$ vertices of type $\tn$. Each of the $\rho$ edges free for $B$ has types $\tn\ta$ and contains only one of them. So there are at least $m>\rho\ge u$ spare vertices.

\smallskip\noindent\emph{The pair $(A_X,B)$.} Let $M'=M_{T-1}(A_X,B)$. By~\eqref{eq:step}, $M'=M\sd X$. At most $w$ elements of $X$ lie outside $M$, so $|M'|\le|M|-\rho+2w=\rho(T-1)$. By Lemma~\ref{lem:kneser} the distance of $A_X$ and $B$ in $\KG(N,k)$ is at most $T-1$, and as $A_X$ is adjacent to $A$, it is equal to $T-1$.

The set $X$ does not contain an end of an edge $f$ that is free for $B$. Indeed, one end of $f$ has type $\ta$ and lies in $A$. The other end $x$ has type $\tn$. If $T$ is even, then $x\notin M$, and $x$ is not a spare vertex. If $T$ is odd, then $x\in M$ is the last vertex on a $B$-side of an arc. It is not a slot, since $T-1>0$, and it is not the last vertex on an $A$-side, since otherwise its arc would be an $AB$-arc with only one vertex.

It follows that no edge is free for both $A_X$ and $B$. For suppose that $f$ is such an edge. Its ends lie in $A\cup X$, and not both in $A$. So one of them lies in $X$, which was excluded.

It remains to show that every $AB$-arc $I'$ of $M'$ has at least $T-1$ vertices, where we now speak of sides with respect to the pair $(A_X,B)$. Let $f$ be the edge free for $B$ at the $B$-side of $I'$, and let $y$ be the end of $f$ in $I'$. Since $X$ contains no end of $f$, the sets $M$ and $M'$ contain the same ends of $f$, so $y$ is also the last vertex on a $B$-side of an arc $I$ of $M$. Starting from $y$, the arc $I'$ follows $I$ up to the first vertex $x$ of $X$ in $I$, which does not belong to $I'$. There is such a vertex $x$: otherwise $I$ has no $A$-side, and $I'=I$ is a $BB$-arc. If $x$ is a slot, there are at least $T-1$ vertices between $x$ and this side of $I$. If $x$ is the last vertex on an $A$-side, then $I$ is an $AB$-arc, and $I'$ has $|I|-1\ge T-1$ vertices.

By induction, there is a walk of length $T-1$ from $A_X$ to $B$ in $\SG(N,k)$. Together with the edge from $A$ to $A_X$ it gives a walk of length $T$ from $A$ to $B$.
\end{proof}

\subsection*{Proof of the theorem}

\begin{proof}[Proof of Theorem~\ref{thm:mono}]
Let $n=2k+r$ with $r\ge1$ and $D=\diam(\SG(n,k))$. We may assume that $D$ is finite. (In fact it is: $\SG(2k+1,k)$ is a cycle, so the theorem shows by induction that all graphs $\SG(n,k)$ with $n\ge2k+1$ are connected.) Let $A\ne B$ be vertices of $\SG(n+1,k)$, and let $T$ be their distance in $\KG(n+1,k)$. By Lemma~\ref{lem:compare}, $T\le D$.

If the assumptions of Proposition~\ref{prop:far} are satisfied, then the distance of $A$ and $B$ in $\SG(n+1,k)$ is $T\le D$. Otherwise an edge is free for both $A$ and $B$, or some $AB$-arc of $M_T(A,B)$ has $\ell\le T-1$ vertices. In the second case the two edges that leave this arc are free for $A$ and for $B$, respectively, and their cyclic distance is at most $\ell$. In both cases there are edges free for $A$ and for $B$ at cyclic distance at most $T-1\le D-1$, and the distance of $A$ and $B$ is at most $D$ by Lemma~\ref{lem:split}.
\end{proof}

\section{Free edges and a lower bound}\label{sec:lower}

Let $N=2k+r$ with $r\ge1$. We call $a\in\Z_N$ a \emph{particle} of a vertex $A$ of $\SG(N,k)$ if the edge $\{a,a+1\}$ is free for $A$, that is, if $a,a+1\notin A$. We measure the difference $b-a$ of two cyclically consecutive particles $a$ and $b$ along the cycle, as an integer between $1$ and $N$; it is $N$ if $r=1$ and $a=b$.

\begin{lemma}\label{lem:free}
Every vertex $A$ of $\SG(N,k)$ has exactly $r$ particles. If $a$ and $b$ are cyclically consecutive particles of $A$, then $b-a$ is odd, and the elements of $A$ between $a$ and $b$ are $a+2,a+4,\dots,b-1$. Conversely, any $r$ elements of $\Z_N$ whose cyclically consecutive differences are odd are the particles of exactly one vertex.
\end{lemma}

\begin{proof}
As $A$ is independent, its $k$ elements meet $2k$ distinct edges of $C_N$, so $N-2k=r$ edges are free for $A$. If $a$ and $b$ are consecutive particles, each edge $\{c,c+1\}$ with $c$ strictly between $a$ and $b$ contains exactly one element of $A$. As $a+1\notin A$ and $b\notin A$, the elements of $A$ between $a$ and $b$ are $a+2,a+4,\dots,b-1$, and $b-a$ is odd. In particular $A$ is determined by its particles. Conversely, let $a_1,\dots,a_r$ be such elements, in cyclic order. The union of the sets $\{a_i+2,a_i+4,\dots,a_{i+1}-1\}$ is independent, has $(N-r)/2=k$ elements, and does not meet the edges $\{a_i,a_i+1\}$, so its particles are $a_1,\dots,a_r$.
\end{proof}

Let $a_i$, $i\in\Z$, be the increasing sequence of all integers whose residues modulo $N$ are particles of $A$. We call it the \emph{sequence} of $A$; it is determined up to a shift of the index. We have $a_{i+r}=a_i+N$, and all differences $a_{i+1}-a_i$ are odd. Let $g(A)$ be the smallest of these differences; for $r=1$ it is $N$.

\begin{lemma}\label{lem:step}
Let $B$ and $B'$ be adjacent vertices of $\SG(N,k)$. Then they have sequences $(b_i)$ and $(b'_i)$ with $|b_i-b'_i|=1$ for all $i$, or $g(B)=g(B')=1$. If $r=3$ and there are no sequences of the first kind, then the sequences can be numbered such that $b_2=b_1+1$, $b'_2=b'_1+1$ and $|b_3-b'_3|=1$.
\end{lemma}

\begin{proof}
Let $X=\Z_N\setminus(B\cup B')$, so $|X|=r$. As $B$ is independent, an edge is free for $B'$ if and only if one of its ends lies in $X$ and the other one in $X\cup B$. In the same way, an edge is free for $B$ if and only if one of its ends lies in $X$ and the other one in $X\cup B'$. Let $R=\{x,x+1,\dots,x+m-1\}$ be a maximal set of consecutive elements of $X$. As $m\le r\le N-2$, the vertices $x-1$ and $x+m$ are different, and they lie in $B\cup B'$. The $m+1$ edges $\{x-1,x\},\dots,\{x+m-1,x+m\}$ have an end in $R$. The $m-1$ inner ones are free for $B$ and for $B'$. Each of the two outer ones is free for $B'$ if its end outside $R$ lies in $B$, and it is free for $B$ if this end lies in $B'$.

We call $R$ \emph{mixed} if one of $x-1$ and $x+m$ lies in $B$ and the other one in $B'$. In this case $m$ consecutive edges with an end in $R$ are free for $B'$, and moved by one position they are those free for $B$. Every edge that is free for $B$ or $B'$ has an end in exactly one of the sets $R$, and the edges with an end in $R$ form a path; so the moved edges keep their cyclic order. Hence, if all sets $R$ are mixed, then $B$ and $B'$ have sequences with $|b_i-b'_i|=1$ for all $i$.

If $x-1$ and $x+m$ both lie in $B$, then all $m+1$ edges are free for $B'$, so $g(B')=1$, and $m-1$ of them are free for $B$. If both lie in $B'$, the same holds with $B$ and $B'$ exchanged. As $B$ and $B'$ have the same number of free edges, these two cases occur equally often. So if not all sets $R$ are mixed, then $g(B)=g(B')=1$.

Let $r=3$, and suppose that not all sets $R$ are mixed. Since $|X|=3$, there are exactly one set $R$ with both neighbours in $B$ and exactly one set $R'$ with both neighbours in $B'$. If $|R|=|R'|=1$, then the third element of $X$ forms a mixed set, which gives $b_3$ and $b'_3$ with $|b_3-b'_3|=1$. The other two free edges of $B'$ share the element of $R$, and the other two free edges of $B$ share the element of $R'$. If $R=\{x,x+1\}$ and $R'=\{y\}$, then the particles of $B'$ are $x-1$, $x$ and $x+1$, and those of $B$ are $y-1$, $y$ and $x$. We take $x-1,x,x+1$ for $b'_1,b'_2,b'_3$, and $b_3=x$. The case $|R|=1$ and $|R'|=2$ is the same with $B$ and $B'$ exchanged.
\end{proof}

\begin{lemma}\label{lem:bound}
Let $A$ and $B$ be vertices of $\SG(N,k)$ with sequences $(a_i)$ and $(b_i)$, and let $T$ be their distance. Then $\frac12(g(A)+g(B))\le T$, or there is an integer $s$ with $|b_{i+s}-a_i|\le T$ for all $i$.
\end{lemma}

\begin{proof}
We use induction on $T$. The case $T=0$ is clear. Let $T\ge1$, and let $B'$ be a neighbour of $B$ at distance $T-1$ from $A$, with sequence $(b'_i)$. By induction, ($\alpha$) $\frac12(g(A)+g(B'))\le T-1$, or ($\beta$) $|b'_{i+s}-a_i|\le T-1$ for some $s$ and all $i$.

Suppose first that $|b_i-b'_i|=1$ for all $i$, after a suitable shift of the index. Then $g(B)\le g(B')+2$, and the claim for $A$ and $B$ follows from ($\alpha$) as well as from ($\beta$).

Otherwise $g(B)=g(B')=1$ by Lemma~\ref{lem:step}. If ($\alpha$) holds, then $\frac12(g(A)+g(B))=\frac12(g(A)+g(B'))\le T-1$. If ($\beta$) holds, choose $i$ with $b'_{i+s+1}-b'_{i+s}=1$. Then $g(A)\le a_{i+1}-a_i\le1+2(T-1)$, and so $\frac12(g(A)+g(B))\le T$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Let $\ell=2\lfloor(k-1)/(r+1)\rfloor+1$. Then $(r+1)\ell\le2(k-1)+r+1<N$. Let $A$ be the vertex with the particles $j\ell$ for $0\le j\le r-1$. It exists by Lemma~\ref{lem:free}, because $\ell$ and $N-(r-1)\ell$ are odd; note that $N-(r-1)\ell>2\ell$. Let $B=A+\ell$, which is the vertex with the particles $j\ell$ for $1\le j\le r$. Then $g(A)=g(B)\ge\ell$. We number the sequences of $A$ and $B$ such that $a_i=(i-1)\ell$ and $b_i=i\ell$ for $1\le i\le r$. If $s\ge0$, then $b_{1+s}-a_1\ge b_1-a_1=\ell$. If $s<0$, then $b_{1+s}-a_1\le b_0-a_1=r\ell-N<-\ell$. So $|b_{1+s}-a_1|\ge\ell$ for every integer $s$, and by Lemma~\ref{lem:bound} the distance of $A$ and $B$ is at least $\ell$. (It is equal to $\ell$, since $A,A+1,\dots,A+\ell$ is a walk.)
\end{proof}

\section{The diameter of \texorpdfstring{$\SG(2k+3,k)$}{SG(2k+3,k)}}\label{sec:three}

In this section $N=2k+3$, so every vertex has three particles. An \emph{arc} is now a path on the cycle $C_N$, and its length is the number of its edges. For $q\in\Z_N$ let $\Pi_q=\{q+2,q+4,\dots,q+N-1\}$.

\subsection*{Walks}

\begin{lemma}\label{lem:steps}
\begin{enumerate}
\item Move each particle of a vertex $v$ by $+1$ or $-1$, so that no two particles at distance $1$ move towards each other. The results are the particles of a neighbour of $v$.
\item For $c\in\Pi_q$ the set $\Pi_q\setminus\{c\}$ is a vertex with particles $q$, $c-1$ and $c$. It is adjacent to $\Pi_{q+1}\setminus\{c'\}$ for every $c'\in\Pi_{q+1}$, to $\Pi_{q-1}\setminus\{c'\}$ for every $c'\in\Pi_{q-1}$, to $\Pi_{q+3}\setminus\{q+2\}$ and to $\Pi_{q-3}\setminus\{q-1\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The difference of two consecutive particles changes by $-2$, $0$ or $2$, and it does not become $-1$. So the new differences are odd and positive, and by Lemma~\ref{lem:free} the moved particles are those of a vertex $w$. Let $a$ and $b$ be consecutive particles of $v$, and let $a+\varepsilon$ and $b+\varepsilon'$ be the moved ones. The elements of $w$ between them are $a+\varepsilon+2,a+\varepsilon+4,\dots,b+\varepsilon'-1$. They lie in $\{a+1,\dots,b\}$ at odd distance from $a$, whereas the elements of $v$ in $\{a+1,\dots,b\}$ are $a+2,a+4,\dots,b-1$, at even distance from $a$. So $v\cap w=\emptyset$.

(2) The set $\Pi_q$ is independent, has $k+1$ elements and meets every edge except $\{q,q+1\}$. Removing $c$ leaves exactly the edges $\{c-1,c\}$ and $\{c,c+1\}$ unmet in addition. The elements of $\Pi_q$ are at distance $2,4,\dots,N-1$ from $q$ in the positive direction. Those of $\Pi_{q+1}$ are at distance $3,5,\dots,N$, so $\Pi_q\cap\Pi_{q+1}=\emptyset$. Those of $\Pi_{q+3}$ are at distance $5,7,\dots,N+2$, so $\Pi_q\cap\Pi_{q+3}=\{q+2\}$. This gives the adjacencies to $\Pi_{q+1}\setminus\{c'\}$ and to $\Pi_{q+3}\setminus\{q+2\}$. With $q-1$ and $q-3$ in place of $q$ we get $\Pi_{q-1}\cap\Pi_q=\emptyset$ and $\Pi_{q-3}\cap\Pi_q=\{q-1\}$, and hence the other two.
\end{proof}

We call $\Pi_q\setminus\{c\}$ a \emph{lump vertex} with \emph{lone particle} $q$ (which need not be unique). For a particle $a$ of a vertex, the \emph{opposite gap} of $a$ is the length of the arc between the other two particles that avoids $a$. The three opposite gaps are odd and add up to $N$.

\begin{lemma}\label{lem:jump}
Let $L\ge1$ and let $J$ be an integer with $|J|\le3L-2$ and $J\equiv L\pmod 2$. For all $c\in\Pi_q$ and $c'\in\Pi_{q+J}$ there is a walk of length $L$ from $\Pi_q\setminus\{c\}$ to $\Pi_{q+J}\setminus\{c'\}$.
\end{lemma}

\begin{proof}
Let $\sigma=1$ if $J\ge0$ and $\sigma=-1$ otherwise. If $J=0$ then $L$ is even, so $L\ge2$; in all cases $|J-\sigma|\le3(L-1)$ and $J-\sigma\equiv L-1\pmod 2$. So $J-\sigma$ is a sum of $L-1$ terms from $\{\pm1,\pm3\}$, and we make these steps by Lemma~\ref{lem:steps}(2). A step of size $\pm3$ determines the next vertex, while a step of size $\pm1$ allows any removed element; so a last step of size $\sigma$ ends at $\Pi_{q+J}\setminus\{c'\}$.
\end{proof}

\begin{lemma}\label{lem:merge}
Let $v$ have particles $x$, $p$, $p+g$ in this cyclic order, where $g$ is the gap opposite $x$, and let $M=(g-1)/2$ and $\varepsilon_1,\dots,\varepsilon_M\in\{1,-1\}$. Then the sets $\{x+\varepsilon_1+\dots+\varepsilon_i,\ p+i,\ p+g-i\}$, $0\le i\le M$, are the particles of the vertices of a walk starting at $v$, and the walk ends at the lump vertex $\Pi_{x'}\setminus\{p+M+1\}$, where $x'=x+\varepsilon_1+\dots+\varepsilon_M$.
\end{lemma}

\begin{proof}
In step $i$ the particles $p+i-1$ and $p+g-i+1$ move towards each other, but before the step their distance along the arc avoiding the third particle is $g-2i+2\ge3$. Both move away from the arc containing the third particle, which moves by $\pm1$ and, by induction, stays strictly inside that arc. So each step is allowed by Lemma~\ref{lem:steps}(1). As $x'$ lies strictly inside the arc from $p+M+1$ to $p+M$, Lemma~\ref{lem:free} shows that the distance from $x'$ forward to $p+M+1$ is even and lies in $[2,N-1]$, that is, $p+M+1\in\Pi_{x'}$. By Lemma~\ref{lem:steps}(2) and Lemma~\ref{lem:free} the last vertex is $\Pi_{x'}\setminus\{p+M+1\}$.
\end{proof}

\begin{lemma}\label{lem:walk}
Let $A$ and $B$ be vertices. Let $a$ be a particle of $A$ with opposite gap $g$, let $b$ be a particle of $B$ with opposite gap $h$, and let $\Delta$ be an integer with $\Delta\equiv b-a\pmod N$. If $T\ge(g+h)/2$, $T\equiv\Delta\pmod 2$ and $3T\ge|\Delta|+g+h$, then the distance of $A$ and $B$ is at most $T$.
\end{lemma}

\begin{proof}
Put $M=(g-1)/2$, $S=(h-1)/2$ and $L=T-M-S\ge1$. Then $|\Delta|\le M+S+3L-2$ and $\Delta\equiv M+L+S\pmod2$. The integers $j_1+J+j_2$ with $|j_1|\le M$, $|J|\le3L-2$, $|j_2|\le S$ and $j_1\equiv M$, $J\equiv L$, $j_2\equiv S\pmod 2$ are exactly the integers in $[-(M+S+3L-2),\,M+S+3L-2]$ that are congruent to $M+L+S$ modulo $2$, so we can write $\Delta=j_1+J+j_2$ in this way. Let $b$, $b'$, $b'+h$ be the particles of $B$ in cyclic order and $\mu=b'+S$. By Lemma~\ref{lem:merge} applied to $B$ with $\sum_i\varepsilon_i=-j_2$, there is a walk $P_B$ of length $S$ from $B$ to $\Pi_{x_2}\setminus\{\mu+1\}$, where $x_2\equiv b-j_2\equiv a+j_1+J\pmod N$. By Lemma~\ref{lem:merge} applied to $A$ with $\sum_i\varepsilon_i=j_1$, there is a walk of length $M$ from $A$ to a lump vertex with lone particle $x_1=a+j_1$, and by Lemma~\ref{lem:jump} there is a walk of length $L$ from it to $\Pi_{x_2}\setminus\{\mu+1\}$, as $x_2\equiv x_1+J$. These two walks, followed by $P_B$ in reverse, form a walk of length $M+L+S=T$ from $A$ to $B$.
\end{proof}

\subsection*{A formula for the distance}

Let $(a_i)$ and $(b_i)$ be sequences of two vertices $A$ and $B$ of $\SG(N,k)$, and put
\[
p_i=a_{i+2}-a_{i+1},\qquad q_j=b_{j+2}-b_{j+1}.
\]
So $p_i$ is the opposite gap of the particle $a_i$ of $A$, and $q_j$ that of $b_j$. These numbers are odd and depend only on $i$ and $j$ modulo $3$, and $p_0+p_1+p_2=q_0+q_1+q_2=N$.

We say that an integer $T\ge0$ is \emph{realized} by $(A,B)$ if one of the following holds.
\begin{itemize}
\item[(R1)] There is an integer $s$ with $|b_{i+s}-a_i|\le T$ and $b_{i+s}-a_i\equiv T\pmod2$ for all $i$.
\item[(R2)] There are integers $i$ and $j$ with $b_j-a_i\equiv T\pmod2$, $p_i+q_j\le2T$ and $|b_j-a_i|+p_i+q_j\le3T$.
\end{itemize}
In (R1) the parity of $b_{i+s}-a_i$ does not depend on $i$, because all differences $a_{i+1}-a_i$ and $b_{i+1}-b_i$ are odd.

\begin{proposition}\label{prop:dist3}
The distance of $A$ and $B$ in $\SG(2k+3,k)$ is the least integer that is realized by $(A,B)$.
\end{proposition}

\begin{proof}
We first show that the distance is at most $T$ if $T$ is realized. For (R2) this is Lemma~\ref{lem:walk}. Let (R1) hold. If $T=0$, then $A=B$. Let $T\ge1$ and $x_i=b_{i+s}-a_i$. For $0\le\tau\le T$ let $c_i(\tau)$ be the integer with
\[
c_i(\tau)\equiv a_i+\tau\pmod2,\qquad a_i+\tfrac{\tau}{T}x_i-1<c_i(\tau)\le a_i+\tfrac{\tau}{T}x_i+1 .
\]
Then $c_i(0)=a_i$, $c_i(T)=b_{i+s}$ and $c_{i+3}(\tau)=c_i(\tau)+N$. The difference $c_i(\tau+1)-c_i(\tau)$ is odd, and as $|x_i|\le T$, its absolute value is less than $3$; so it is $1$ or $-1$. The difference of $a_{i+1}+\frac{\tau}{T}x_{i+1}$ and $a_i+\frac{\tau}{T}x_i$ is a convex combination of $a_{i+1}-a_i$ and $b_{i+1+s}-b_{i+s}$, so it is at least $1$. Hence $c_{i+1}(\tau)-c_i(\tau)>-1$, and as this number is odd, it is at least $1$. So for every $\tau$ the integers $c_i(\tau)$ form the sequence of a vertex $A_\tau$. By Lemma~\ref{lem:steps}(1) the vertices $A_\tau$ and $A_{\tau+1}$ are adjacent, and $A_0,A_1,\dots,A_T$ is a walk from $A$ to $B$.

Now we show that $T+1$ is realized by $(A,B)$ if $T$ is realized by $(A,B')$ and $B'$ is adjacent to $B$. Since $0$ is realized by $(A,A)$, it follows that the length of every walk from $A$ to $B$ is realized by $(A,B)$, and this proves the proposition. Let $(b'_i)$ be the sequence of $B'$ and $q'_j=b'_{j+2}-b'_{j+1}$.

If $|b_i-b'_i|=1$ for all $i$, the claim is clear for (R1), and for (R2) it follows from $|b_j-a_i|\le|b'_j-a_i|+1$ and $q_j\le q'_j+2$. Otherwise we number the sequences as in the last part of Lemma~\ref{lem:step}. Then $b'_2=b'_1+1$, $q_3=q'_3=1$ and $|b_3-b'_3|=1$.

Suppose that $T$ is realized by $(A,B')$ as in (R1), and let $i=1-s$, so that $b'_1,b'_2,b'_3$ correspond to $a_i,a_{i+1},a_{i+2}$. Then $p_{i+2}=a_{i+1}-a_i\le b'_2-b'_1+2T=2T+1$, and $|b_3-a_{i+2}|\le T+1$. So (R2) holds for $T+1$ with $a_{i+2}$ and $b_3$.

Suppose that $T$ is realized by $(A,B')$ as in (R2), with $a_i$ and $b'_j$. Adding a multiple of $3$ to $i$ and $j$, we may assume that $j\in\{1,2,3\}$. If $j=3$, then (R2) holds for $T+1$ with $a_i$ and $b_3$, since $q_3=q'_3$. Let $j=1$. Then $b'_3-b'_1=1+q'_1$, and this number is even. So $b_3-a_i\equiv T+1\pmod2$ and $|b_3-a_i|\le|b'_1-a_i|+q'_1+2$. Moreover $p_i+q_3\le p_i+q'_1\le2T$ and $|b_3-a_i|+p_i+q_3\le|b'_1-a_i|+p_i+q'_1+3\le3T+3$. So (R2) holds for $T+1$ with $a_i$ and $b_3$. The case $j=2$ is the same, with $b'_0=b'_2-(1+q'_2)$ and $b_0$ in place of $b'_3$ and $b_3$.
\end{proof}

\subsection*{The largest distance}

We put $L_k=3\lfloor k/5\rfloor+\min\{k\bmod5,3\}$. The following two proofs give Theorem~\ref{thm:three}.

\begin{proof}[Proof of $\diam(\SG(2k+3,k))\ge L_k$]
For $k=1$ the claim is trivial, so let $k\ge2$. Let $k=5m+e$ with $0\le e\le4$, let $u=2m+1$, and let $v$, $w$ and $\delta$ be as follows.
\begin{center}
\begin{tabular}{@{}c l l l l l@{}}
\toprule
$e$ & $0$ & $1$ & $2$ & $3$ & $4$\\
\midrule
$v$ & $4m+1$ & $4m+1$ & $4m+3$ & $4m+3$ & $4m+5$\\
$w$ & $4m+1$ & $4m+3$ & $4m+3$ & $4m+5$ & $4m+5$\\
$\delta$ & $m$ & $m+1$ & $m$ & $m+1$ & $m$\\
$L_k$ & $3m$ & $3m+1$ & $3m+2$ & $3m+3$ & $3m+3$\\
\bottomrule
\end{tabular}
\end{center}
Then $u+v+w=N$ and $u<v\le w$. Let $A$ be the vertex with $a_0,a_1,a_2=0,u,u+v$, and $B$ the vertex with $b_0,b_1,b_2=\delta,\delta+v,\delta+v+u$. We show that no $T<L_k$ is realized by $(A,B)$.

Consider (R1). For $s=0$ the differences $b_{i+s}-a_i$ are $\delta$, $\delta+v-u$, $\delta$, and for $s=-1$ they are $\delta-w$, $\delta-u$, $\delta-u$. For $s\ge1$ we have $b_s-a_0\ge\delta+v$, and for $s\le-2$ we have $a_0-b_s\ge u+w-\delta$. So $T\ge\min\{\delta+v-u,\,w-\delta\}$. As $\delta+v-u=3m+e$ and $w-\delta=3m+e+1$, this gives $T\ge L_k$.

Consider (R2). Here $(p_0,p_1,p_2)=(v,w,u)$ and $(q_0,q_1,q_2)=(u,w,v)$. The inequality $p_i+q_j\le2T$ alone gives $T\ge L_k$, except in two cases.

The first one is $p_i+q_j=2u=4m+2$. Then $b_j-a_i\equiv\delta-u-v\pmod N$, so $|b_j-a_i|$ is $u+v-\delta$, or $w+\delta$, or larger than both. For $e=0,\dots,4$ the smaller one of $u+v-\delta$ and $w+\delta$ is $5m+1$, $5m+1$, $5m+3$, $5m+3$, $5m+5$, and $|b_j-a_i|+4m+2\le3T$ gives $T\ge3m+1$, $3m+1$, $3m+2$, $3m+2$, $3m+3$. This is enough unless $e=3$ and $T=3m+2$. In this case $|b_j-a_i|\le3T-4m-2=5m+4$, so $b_j-a_i=-(u+v-\delta)=-(5m+3)$. This number is not congruent to $T$ modulo $2$.

The second one is $e=3$ and $p_i+q_j=u+v=6m+4$. Then $b_j-a_i\equiv\delta\pmod N$, and we have to exclude $T=3m+2$. If $b_j-a_i=\delta=m+1$, this number is not congruent to $T$ modulo $2$. Otherwise $|b_j-a_i|\ge N-\delta=9m+8>3T$.
\end{proof}

\begin{proof}[Proof of $\diam(\SG(2k+3,k))\le L_k$]
For $k=1$ the graph is complete. By the results of~\cite{LPTV} the diameter is $2$ for $k=2$, $3$ for $3\le k\le5$, and $4$ for $k=6$. So let $k\ge7$. Let $T=L_k$ and $\gamma=10T-3N$. Then $T\ge5$, and $\gamma$ is $-9,-5,-1,3,-3$ for $k\equiv0,1,2,3,4\pmod5$. Suppose that the distance of $A$ and $B$ is larger than $T$. By Proposition~\ref{prop:dist3}, neither $T$ nor $T-1$ is realized by $(A,B)$. For (R1) this means that
\begin{equation}\label{eq:r1}
\text{for every integer $s$ there is an $i$ with $|b_{i+s}-a_i|\ge T+1$.}
\end{equation}
For (R2) it means the following. For all integers $i$ and $j$, the numbers $\Delta=b_j-a_i$ and $S=p_i+q_j$, of which $S$ is even, satisfy
\begin{equation}\label{eq:r2}
\begin{aligned}
S\ge2T+2\ \text{ or }\ |\Delta|+S\ge3T+2,&\quad\text{if }\Delta\equiv T\pmod2,\\
S\ge2T\ \text{ or }\ |\Delta|+S\ge3T-1,&\quad\text{if }\Delta\not\equiv T\pmod2.
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{eq:r3}
\text{if $|b_j-a_i|\le T$, then $p_i+q_j\ge2T$.}
\end{equation}

Let $s$ be the largest integer such that $b_{i+s}-a_i\le-T-1$ for some $i$. We number $(b_i)$ such that $s=0$, and put
\[
I=\{i\in\Z: b_i-a_i\le-T-1\},\qquad J=\{j\in\Z: b_{j+1}-a_j\ge T+1\}.
\]
Both sets are unions of residue classes modulo $3$, and $I\ne\emptyset$. By the choice of $s$ we have $b_{i+1}-a_i\ge-T$ for all $i$, so $J\ne\emptyset$ by~\eqref{eq:r1}.

\smallskip\noindent\emph{Case 1: there is an $i\in I$ with $i+1\in J$.} We may assume that $i=0$, so $b_0-a_0\le-T-1$ and $b_2-a_1\ge T+1$. Let $p=p_2=a_1-a_0$ and $q=q_1=b_3-b_2$. Then $N-p-q=(b_2-a_1)-(b_0-a_0)\ge2T+2$. As $N$ is odd and $p+q$ is even, $p+q\le N-2T-3$, and this is at most $2T-2$ because $3N=10T-\gamma\le12T+3$. There is an integer $\Delta$ with $0\le\Delta<N$ and $\Delta\equiv b_1-a_2\pmod N$. Both $\Delta$ and $\Delta-N$ are differences $b_1-a_i$ with $i\equiv2\pmod3$, for which $p_i=p$, and they have different parity. As $p+q\le2T-2$, \eqref{eq:r2} gives
\[
N+2(p+q)=\bigl(|\Delta|+p+q\bigr)+\bigl(|\Delta-N|+p+q\bigr)\ge(3T+2)+(3T-1)=6T+1 .
\]
With $p+q\le N-2T-3$ we get $3N\ge10T+7$, that is, $\gamma\le-7$. So $\gamma=-9$, and we have $k=5t$, $T=3t$ and $N=10t+3$ for some integer $t$. The two inequalities for $p+q$ now read $p+q\le4t$ and $2(p+q)\ge8t-2$, so
\begin{equation}\label{eq:pq}
p+q=4t,
\end{equation}
and $(b_2-a_1)-(b_0-a_0)=N-4t=2T+3$. Replacing $a_i$ by $-a_{1-i}$ and $b_i$ by $-b_{2-i}$ for all $i$ exchanges $a_0-b_0$ and $b_2-a_1$ and does not change $p$ and $q$. So we may assume that $b_0=a_0-T-1$ and $b_2=a_1+T+2$. Let
\[
P=p_0=a_2-a_1,\quad P'=p_1=a_3-a_2,\quad Q=q_0=b_2-b_1,\quad Q'=q_2=b_1-b_0,
\]
so $p+P+P'=q+Q+Q'=N$.

The number $b_1-a_{-1}=P'+Q'-T-1$ is not congruent to $T$ modulo $2$, and $b_1-a_2=P'+Q'-T-1-N$ is. By~\eqref{eq:r2} and~\eqref{eq:pq} their absolute values are at least $5t-1$ and $5t+2$, respectively. Since $2\le P'+Q'\le2N-p-q-2$, the first number is at least $-T+1>-(5t-1)$, and the second one is at most $N-4t-T-3=3t<5t+2$. So $5t-1\le P'+Q'-T-1\le N-(5t+2)$, and as $P'+Q'$ is even,
\begin{equation}\label{eq:PQ}
P'+Q'\in\{8t,\,8t+2\},\qquad P+Q=2N-4t-(P'+Q')\in\{8t+6,\,8t+4\}.
\end{equation}

We apply~\eqref{eq:r2} to four pairs. Each line gives a difference $b_j-a_i$ and its parity, and then the two alternatives of~\eqref{eq:r2}; all congruences are modulo $2$.
\begin{itemize}
\item[(i)] $b_1-a_0=Q'-3t-1\equiv T$: $P+q\ge6t+2$ or $|Q'-3t-1|+P+q\ge9t+2$.
\item[(ii)] $b_1-a_1=Q'-3t-1-p\not\equiv T$: $P'+q\ge6t$ or $|Q'-3t-1-p|+P'+q\ge9t-1$.
\item[(iii)] $b_2-a_2=3t+2-P\not\equiv T$: $p+Q'\ge6t$ or $|P-3t-2|+p+Q'\ge9t-1$.
\item[(iv)] $b_3-a_2=P'-3t-1\equiv T$: $p+Q\ge6t+2$ or $|P'-3t-1|+p+Q\ge9t+2$.
\end{itemize}
The first inequalities of the four lines do not hold together. Indeed, the one in (ii) gives $P=N-p-P'\le4t+3-p+q$, and with the one in (i) we get $6t+2\le P+q\le4t+3-p+2q=3q+3$. So $q\ge2t$, and as $q$ is odd, $q\ge2t+1$. In the same way (iii) and (iv) give $p\ge2t+1$. This contradicts~\eqref{eq:pq}. If the first inequality of a line fails, the second one holds, and we have, respectively,
\begin{itemize}
\item[(i$'$)] $P+q\le6t$ and $Q'\ge6t+3$;
\item[(ii$'$)] $P'+q\le6t-2$, and $Q'\ge6t+2+p$ or $Q'\le p$;
\item[(iii$'$)] $p+Q'\le6t-2$, and $P\ge6t+3$ or $P=1$;
\item[(iv$'$)] $p+Q\le6t$ and $P'\ge6t+3$.
\end{itemize}
We show that each of these is impossible.

Let (i$'$) hold. By~\eqref{eq:PQ}, $P'\le2t-1$. Moreover $Q=N-q-Q'\le4t-q=p$, so $P\ge8t+4-p$ by~\eqref{eq:PQ}. With $P+q\le6t$ this gives $p-q\ge2t+4$, and so $p\ge3t+2$ and $q\le t-2$. Then $P'+q<6t$, and (ii$'$) holds. But $Q'\ge6t+2+p\ge9t+4$ contradicts~\eqref{eq:PQ}, and $Q'\le p\le4t-1$ contradicts $Q'\ge6t+3$.

Let (iv$'$) hold. By~\eqref{eq:PQ}, $Q'\le2t-1$. Moreover $P=N-p-P'\le4t-p=q$, so $Q\ge8t+4-q$ by~\eqref{eq:PQ}. With $p+Q\le6t$ this gives $q-p\ge2t+4$, and so $q\ge3t+2$ and $p\le t-2$. Then $p+Q'<6t$, and (iii$'$) holds. But $P\ge6t+3$ contradicts $P\le q\le4t-1$, and $P=1$ gives $Q\ge8t+3$ by~\eqref{eq:PQ}, which contradicts $p+Q\le6t$.

Let (ii$'$) hold. If $Q'\ge6t+2+p$, then $Q=N-q-Q'\le1$, so $p+Q\le4t$, and (iv$'$) holds; but $P'\ge6t+3$ contradicts $P'+q\le6t-2$. If $Q'\le p$, then $P'\ge8t-p$ by~\eqref{eq:PQ}. With $P'+q\le6t-2$ this gives $p-q\ge2t+2$, and so $p\ge3t+1$ and $q\le t-1$. Moreover $Q=N-q-Q'\ge N-4t=6t+3$, so $P\le2t+3$ by~\eqref{eq:PQ}. Then $P+q\le3t+2<6t+2$, and (i$'$) holds; but $Q'\ge6t+3$ contradicts $Q'\le p$.

Let (iii$'$) hold. If $P\ge6t+3$, then $P'=N-p-P\le4t-p=q$, so $Q'\ge8t-q$ by~\eqref{eq:PQ}. With $p+Q'\le6t-2$ this gives $q-p\ge2t+2$, and so $p\le t-1$. Moreover $Q\le2t+3$ by~\eqref{eq:PQ}. Then $p+Q\le3t+2<6t+2$, and (iv$'$) holds; but $P'\ge6t+3$ contradicts $P'\le q$. If $P=1$, then $P+q\le4t<6t+2$, and (i$'$) holds; but $Q'\ge6t+3$ contradicts $p+Q'\le6t-2$. So Case~1 does not occur.

\smallskip\noindent\emph{Case 2: $I\cap J\ne\emptyset$, and Case~1 does not occur.} We may assume that $0\in I\cap J$. Then $1\notin J$ and $-1\notin I$. Besides these facts we use only~\eqref{eq:r2} and~\eqref{eq:r3} in this case, and not the choice of $s$. Let
\[
d=b_1-a_0,\quad h=q_1=b_3-b_2,\qquad d'=a_0-b_0,\quad h'=q_0=b_2-b_1,\qquad H=h+h'.
\]
Then $d,d'\ge T+1$. The number $d+d'=b_1-b_0=N-H$ is odd, so it is at least $2T+3$, and $H\le N-2T-3$. Let $y=p_2=a_1-a_0$ and $z=p_1=a_0-a_{-1}$, so $p_0=N-y-z$. Replacing $a_i$ by $-a_{-i}$ and $b_i$ by $-b_{1-i}$ for all $i$ exchanges $d,h,y$ with $d',h',z$. It also exchanges the conditions $1\in I$ and $-1\in J$, and the conditions $1\in J$ and $-1\in I$. We call this the reflection.

(a) Suppose that $1\notin I$ and $-1\notin J$. Then $b_1-a_1\ge-T$ and $b_1-a_1<b_2-a_1\le T$. So $z+h=p_1+q_1\ge2T$ by~\eqref{eq:r3}, and by the reflection $y+h'\ge2T$. Hence $y+z\ge4T-H$ and
\begin{equation}\label{eq:p0}
p_0\le N-4T+H\le2N-6T-3 .
\end{equation}
We apply~\eqref{eq:r2} to $a_0$ and $b_1$, where $\Delta=d$ and $S=p_0+h$, and to $a_0$ and $b_0$, where $\Delta=-d'$ and $S=p_0+h'$. These two values of $\Delta$ have different parity, since $d+d'$ is odd. If $p_0+h$ and $p_0+h'$ are at most $2T-2$, then $6T+1\le d+d'+2p_0+H=N+2p_0\le5N-12T-6$. With $3N=10T-\gamma$ this gives $4T\le-5\gamma-21$. As $T\ge5$, we get $\gamma=-9$ and $T\le6$, that is, $k=10$. Otherwise we may assume by the reflection that $p_0+h\ge2T$. Then $h\ge6T-N-H$ by~\eqref{eq:p0}, and $h'=H-h\le2H+N-6T\le3N-10T-6=-\gamma-6$. As $h'\ge1$, this gives $\gamma=-9$ and $h'\le3$. Then $k\ge10$ and $T\ge6$, so $p_0+h'\le2N-6T=(2T+18)/3\le2T-2$, and~\eqref{eq:r2} gives $d'+p_0+h'\ge3T-1$. But $d'=N-H-d\le N-H-T-1$ and $p_0\le N-4T+H$, so $3T-1\le2N-5T+2$. With $3N=10T+9$ this gives $4T\le27$, and again $k=10$.

It remains to exclude $k=10$, where $T=6$ and $N=23$. Then $H\le8$, and $p_0\le H-1\le7$ by~\eqref{eq:p0}. In the first case above, $37\le N+2p_0$ gives $p_0=7$ and $H=8$. In the second case, $17\le d'+p_0+h'\le(16-H)+(H-1)+h'$ gives $h'\ge2$, and so $h'=3$. Then $12\le p_0+h=p_0+H-3\le2H-4$, so again $H=8$ and $p_0=7$. Hence $y+z=N-p_0=16$, and as $z+h\ge12$ and $y+h'\ge12$, we have $z+h=y+h'=12=2T$. These are the values of $S$ for $\Delta=b_1-a_1=d-y$ and for $\Delta=b_0-a_{-1}=z-d'$. Both values of $\Delta$ satisfy $|\Delta|\le T$, so~\eqref{eq:r2} shows that $\Delta\not\equiv T\pmod2$. As $y$ and $z$ are odd and $T$ is even, $d$ and $d'$ are both even. This contradicts $d+d'=N-H=15$.

(b) Suppose that $1\in I$ or $-1\in J$. By the reflection we may assume that $1\in I$, so $f=a_1-b_1\ge T+1$. Then $y=d+f\ge2T+2$, and as $y$ is odd, $W=p_0+z=N-y\le N-2T-3$. We apply~\eqref{eq:r2} to $a_1$ and $b_1$, where $|\Delta|=f$ and $S=z+h$, and to $a_0$ and $b_0$, where $|\Delta|=d'$ and $S=p_0+h'$. The sum of the two values of $S$ is $W+H$. Moreover $f=y-d\le N-W-T-1$ and $d'=N-H-d\le N-H-T-1$. If both values of $S$ are at most $2T-2$, then $6T-2\le f+d'+W+H\le2N-2T-2$, so $4T\le N$, and with $3N=10T-\gamma$ this gives $2T\le-\gamma\le9$, a contradiction. If one value of $S$ is at least $2T$, then the other one is at most $W+H-2T\le2N-6T-6\le2T-2$. So~\eqref{eq:r2} gives $3T-1\le f+W+H-2T\le N+H-3T-1$ or $3T-1\le d'+W+H-2T\le N+W-3T-1$. In both cases $3T-1\le2N-5T-4$, and with $3N=10T-\gamma$ this gives $4T\le-2\gamma-9\le9$, a contradiction.

\smallskip\noindent\emph{Case 3: $I\cap J=\emptyset$, and Case~1 does not occur.} Then $j\equiv i-1\pmod3$ for all $i\in I$ and $j\in J$. We may assume that $0\in I$. Then $I$ consists of the integers $i\equiv0\pmod3$ and $J$ of the integers $j\equiv-1\pmod3$. We exchange $A$ and $B$: let $a^*_i=b_i$ and $b^*_i=a_{i-1}$ for all $i$. The conditions~\eqref{eq:r2} and~\eqref{eq:r3} are symmetric in $A$ and $B$, so they also hold for these sequences. We have $b^*_i-a^*_i=-(b_i-a_{i-1})\le-T-1$ if and only if $i-1\in J$, and $b^*_{i+1}-a^*_i=-(b_i-a_i)\ge T+1$ if and only if $i\in I$. So for the sequences $(a^*_i)$ and $(b^*_i)$ both sets corresponding to $I$ and $J$ consist of the integers $i\equiv0\pmod3$. Hence everything that was used in Case~2 holds for these sequences, and we get a contradiction as in Case~2.
\end{proof}

\section{Computations}\label{sec:data}

Table~\ref{tab:diam} lists exact values of $\diam(\SG(2k+r,k))$ computed by breadth-first search from one vertex of each orbit of the dihedral group. A second program, written independently, confirmed all $82$ entries and the value for $\SG(54,25)$ given below. The programs and their logs are in the ancillary files.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l l@{}}
\toprule
$r$ & $k:\diam(\SG(2k+r,k))$\\
\midrule
$2$ & 6:5, 7:6, 8:6, 9:7, 10:8, 11:9, 12:9, 13:10, 14:11, 15:12, 16:12, 17:13, 18:14, 19:15, 20:15, 21:16, 22:17\\
$3$ & 7:5, 8:6, 9:6, 10:6, 11:7, 12:8, 13:9, 14:9, 15:9, 16:10, 17:11, 18:12, 19:12, 20:12,\\
    & 21:13, 22:14, 23:15, 24:15, 25:15, 26:16, 27:17, 28:18, 29:18, 30:18\\
$4$ & 8:5, 9:5, 10:6, 11:6, 12:6, 13:7, 14:7, 15:8, 16:9, 17:9, 18:9, 19:10, 20:10, 21:11, 22:11, 23:12, 24:12\\
$5$ & 9:5, 10:5, 11:5, 12:6, 13:6, 14:6, 15:7, 16:7, 17:7, 18:8, 19:9, 20:9\\
$6$ & 10:4, 11:5, 12:5, 13:5, 14:6, 15:6, 16:6, 17:7\\
$7$ & 11:4, 12:5, 13:5, 14:5\\
\bottomrule
\end{tabular}
\caption{Exact diameters of $\SG(2k+r,k)$.}\label{tab:diam}
\end{table}

\begin{corollary}\label{cor:conj2}
Conjecture~\eqref{eq:conj2} of~\cite{LPTV} is false. For $r=2$ the difference in~\eqref{eq:conj2} is $\lceil3k/4\rceil-3\lfloor k/5\rfloor-\min\{k\bmod5,\,3\}=3k/20+O(1)$; it is at least $2$ for $k\in\{10,11\}$ and for all $k\ge14$. For $r=3$ the difference is $2$ for $k=12$ and $3$ for $k=18$.
\end{corollary}

\begin{proof}
The case $r=2$ follows from Theorems~\ref{thm:main} and~\ref{thm:three}. Since $L_k\le(3k+6)/5$, the difference is at least $(3k-24)/20$, which is larger than $1$ for $k\ge15$, and for $k=10,11,14$ it is $2$. For $r=3$, Theorem~\ref{thm:three} gives $8$ and $12$ for $k=12$ and $k=18$, and by Table~\ref{tab:diam} the diameters for $r=4$ are $6$ and $9$.
\end{proof}

For $k\le9$ the conjecture is true, by Theorems~\ref{thm:main} and~\ref{thm:three}, Table~\ref{tab:diam} and the results of~\cite{LPTV}. So the smallest counterexample is $\diam(\SG(22,10))=8$, $\diam(\SG(23,10))=6$. With~\eqref{eq:lptv} in place of Theorem~\ref{thm:main}, the pair $k=10$, $r=2$ would not be a counterexample.

The row $r=2$ of Table~\ref{tab:diam} agrees with Theorem~\ref{thm:main}, and all values are consistent with Theorems~\ref{thm:mono} and~\ref{thm:lower} and with the bounds of Section~\ref{sec:bounds}. The row $r=3$ agrees with Theorem~\ref{thm:three}; for $31\le k\le45$ we also confirmed the formula of Theorem~\ref{thm:three} with a version of the first program that handles $n>64$.

For $r=4$ the values in Table~\ref{tab:diam} equal $\lceil k/2\rceil$ except for $k\in\{8,10,16\}$, where they are one larger and attain the bound of Theorem~\ref{thm:upper}; moreover, $\diam(\SG(54,25))=12=\lceil 25/2\rceil-1$. So for $r\le4$ all our values are close to $3k/(r+2)$: this is $k$ for $r=1$, $3k/4$ for $r=2$ as in Theorem~\ref{thm:main}, $3k/5$ for $r=3$ as in Theorem~\ref{thm:three}, and $k/2$ for $r=4$. The first version of this note suggested that $\diam(\SG(2k+r,k))=3k/(r+2)+O(1)$ for every fixed $r$. This is wrong: by Theorem~\ref{thm:upper} it fails for $r=6$ and for every $r\ge8$, since $2/r<3/(r+2)$ for even $r>4$ and $2/(r-1)<3/(r+2)$ for odd $r>7$.

\subsection*{Open problems}
In general the exact diameter of $\SG(2k+r,k)$ is open for $4\le r<2\lceil k/3\rceil$. For $r\le3$ it is $3k/(r+2)+O(1)$. Is it $k/2+O(1)$ for $r=4$, as Table~\ref{tab:diam} suggests? For $r=4$ this would mean that the upper bound of Theorem~\ref{thm:upper} is best possible up to an additive constant. For which other fixed $r$ is this the case? By~\eqref{eq:both}, for fixed $r\ge2$ all limit points of $\diam(\SG(2k+r,k))/k$ as $k\to\infty$ lie between $2/(r+1)$ and $2/(r-1)$. Does the limit exist for every fixed $r\ge4$, and what is its value?

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.


\begin{thebibliography}{9}
\bibitem{AHKS} C.~Arana, P.~Haxell, T.~Kaiser and M.~Stehl\'ik, The chromatic number of $G$-stable Kneser graphs, arXiv:2610.17884v1 (2026).
\bibitem{LPTV} A.~V.~Ledezma, A.~Pastine, P.~Torres and M.~Valencia-Pabon, On the diameter of Schrijver graphs, \emph{Discrete Appl.\ Math.} 350 (2024), 15--30; arXiv:2112.01884v2.
\bibitem{Schrijver} A.~Schrijver, Vertex-critical subgraphs of Kneser graphs, \emph{Nieuw Arch.\ Wisk.\ (3)} 26 (1978), 454--461.
\bibitem{ST20} G.~Simonyi and G.~Tardos, On $4$-chromatic Schrijver graphs: their structure, non-$3$-colorability, and critical edges, \emph{Acta Math.\ Hungar.} 161 (2020), no.~2, 583--617; numbering of results follows arXiv:1912.03724v1.
\bibitem{VPV} M.~Valencia-Pabon and J.-C.~Vera, On the diameter of Kneser graphs, \emph{Discrete Math.} 305 (2005), 383--385; numbering of results follows the authors' preprint.
\end{thebibliography}
\end{document}